\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[marginal]{footmisc}
\usepackage{microtype,needspace}
\usepackage[hidelinks]{hyperref}
\usepackage{bookmark}

\allowdisplaybreaks[1]

\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\EE}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\R}{\mathcal R}
\newcommand{\F}{\mathcal F}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\KL}{D_{\mathrm{KL}}}
\newcommand{\hd}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\begin{document}
\title{\bfseries\Large A direct proof of the hypergraph removal lemma}
\author{Jianfeng Hou\thanks{Email: jfhou@fzu.edu.cn}\qquad\qquad
Hongbin Zhao\thanks{Email: hbzhao2024@163.com}\\
\small Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian, China}
\maketitle
\begin{abstract}
We give a direct finite proof of the hypergraph removal
lemma with improved quantitative bounds.
For a fixed $r$-uniform hypergraph $F$ with at least one
edge, let $h(F)$ be the height of the partially ordered
set of nonempty intersections of its edges.
We show that for every $0<\varepsilon\le1$, any $n$-vertex
$r$-uniform hypergraph with at most $\delta n^{|V(F)|}$
labelled copies of $F$ can be made $F$-free by deleting
at most $\varepsilon n^r$ edges, where
\[
 \delta^{-1}
 = A_{h(F)}\big(O_F(\log(2/\varepsilon))\big)
\]
and $A_j$ denotes the $j$th Ackermann function.
This recovers Fox's logarithmic tower bound for graphs
and achieves the quantitative improvement suggested by
Moshkovitz and Shapira for general hypergraphs.
Moreover, it shows that the Ackermann level can be
controlled by the intersection structure of $F$ rather
than its uniformity alone.
Our proof establishes a weighted inequality on finite
product spaces by identifying the first level at which
conditional compatibility or a counting estimate fails
and converting this failure into local refinements
controlled by relative entropy at the top level and
$L^2$ energy at lower levels.
The method avoids hypergraph regularity and also yields
coloured and nonuniform removal lemmas.
\medskip
\end{abstract}
\noindent\textbf{Keywords:} Hypergraph removal lemma, Ackermann-type bounds, product spaces, relative entropy, random sampling.

\noindent\textbf{2020 Mathematics Subject Classification:}
Primary 05C65; Secondary 05C35, 05D40.

\section{Introduction}\label{sec:intro}

The hypergraph regularity lemma, extending Szemer\'edi's
regularity lemma for graphs~\cite{Sz}, is one of the
fundamental tools in extremal combinatorics. Roughly speaking, it provides a bounded
hierarchical decomposition of a hypergraph into pieces
on which the edges are distributed in a sufficiently
uniform manner. Together with a suitable counting lemma,
this makes it possible to count copies of fixed
hypergraphs. Several versions of hypergraph regularity
were developed by Gowers~\cite{Gow3,Gow}, R\"odl, Skokan,
Nagle and Schacht~\cite{RS,NRS}, and others
(see, e.g.,~\cite{RSch1,RSch2,TaoFinite}).

A major drawback of the hypergraph regularity lemma is
the dependence of the size of a regular partition on
the regularity parameters. To describe this dependence,
for positive integers $j,t$, define the \emph{Ackermann functions} by
\[
 A_1(t)=2^t,\qquad A_{j+1}(1)=2,\qquad
 A_{j+1}(t+1)=A_j(A_{j+1}(t)).
\]
Thus $A_2$ is the \emph{tower function} and $A_3$ is the \emph{wowzer
function}. For $r\ge2$, the known versions of the regularity
lemma for $r$-uniform hypergraphs give bounds at the
level of the $r$th Ackermann function. Gowers~\cite{GowLB}
showed that tower-type bounds are necessary for graph
regularity. Moshkovitz and Shapira~\cite{MS} extended this
to hypergraphs, establishing Ackermann-type lower bounds
even for a very weak notion of hypergraph regularity.
It is therefore natural to ask whether one can avoid
these quantitative limitations in applications of the
regularity lemma.

One of the most important such applications is the
\emph{hypergraph removal lemma}. Recall that for an integer $r\ge 2$, an \emph{$r$-uniform hypergraph} (henceforth an \emph{$r$-graph}) $\mathcal{H}$ is a collection of $r$-subsets of some set $V$. 
We call $V$ the \emph{vertex set} of $\mathcal{H}$ and write $v(\mathcal{H})=|V|$. 
A labelled copy of an $r$-graph $F$ in $\mathcal{H}$ 
is an injection $\phi\colon V(F)\to V(\mathcal{H})$ such that
$\phi(e)\in E(\mathcal{H})$ for every $e\in E(F)$. We say that
$\mathcal{H}$ is $F$-free if it contains no copy of $F$.
The hypergraph removal lemma states that for every
$r$-graph $F$ with at least one edge and every
$\varepsilon>0$, there exists $\delta>0$ such that
every $n$-vertex $r$-graph containing at most
$\delta n^{v(F)}$ labelled copies of $F$ can be made
$F$-free by deleting at most $\varepsilon n^r$ edges.

The first removal argument, by Ruzsa and Szemer\'edi \cite{RuzSz} for triangles, implies Roth's theorem on
three-term arithmetic progressions.
Graph removal is implicit in the work of Erd\H os, Frankl and R\"odl \cite{EFR}, explicit for cliques in \cite{ADLRY}, and explicit for general graphs in \cite{Fur}, with a full history given in \cite[Section~1]{CF}.
 The hypergraph
removal lemma has since found many applications,
including combinatorial proofs of the multidimensional
Szemer\'edi theorem~\cite{Gow,RSapp}, removal lemmas
for systems of linear equations~\cite{KSV,ShGreen},
and results on property testing~\cite{AT}.

A basic quantitative question is how large $\delta$
can be taken as a function of $\varepsilon$ for a fixed
$r$-graph $F$. The bounds obtained from the hypergraph regularity lemma are of the form
$\delta^{-1}\le A_r((1/\varepsilon)^{O_F(1)})$
or worse (see~\cite[Section~6.5]{CF}). However, lower
bounds for regularity need not yield lower bounds for
removal. In 2011, Fox~\cite{Fox} proved the graph removal
lemma without using Szemer\'edi's regularity lemma and
improved the bound to $\delta^{-1}\le A_2(O_F(\log(2/\varepsilon))).$
In the concluding discussion of his paper, Fox
\cite[p.~577]{Fox} asked for proofs of hypergraph removal lemma 
and its arithmetic consequences avoiding regularity.
Conlon and Fox~\cite{CFbounds} subsequently gave a
tower-type bound for induced graph removal despite the
wowzer-type lower bound for strong regularity.

For general $r$-graphs, Moshkovitz and Shapira~\cite{MS}
suggested that the following quantitative improvement
should be possible:
\begin{equation}\label{eq:intro-ms-bound}
 \delta^{-1}\le A_r(O_F(\log(2/\varepsilon))).
\end{equation}
Although there
are qualitative proofs of the hypergraph removal
lemma that avoid regularity~\cite{Tao,Austin,ES},
the problem is to obtain explicit bounds of this
strength without using regularity.

In this paper, we give a direct proof of
the hypergraph removal lemma which establishes
\eqref{eq:intro-ms-bound}. In fact, we obtain a
stronger bound in which $r$ is replaced by a
parameter determined by the intersections of the
edges of $F$.

For a nonempty finite family $\F$ of nonempty sets, let
\[
 \D(\F)=\Bigl\{\bigcap_{e\in\mathcal A}e:
 \emptyset\ne\mathcal A\subseteq\F\Bigr\}\setminus\{\emptyset\}.
\]
The \emph{intersection height} $h(\F)$ is the maximum length
of a strictly increasing chain of sets in $\D(\F)$:
\[
 h(\F)=\max\{k:\exists\,S_1\subsetneq\cdots\subsetneq S_k
 \text{ in }\D(\F)\}.
\]
We write $h(F)=h(E(F))$ for a hypergraph $F$. Our main result is the following.

\begin{theorem}\label{t:main}
For $r\ge 2$, let $F$ be a fixed simple $r$-graph with  at least one edge.
There is a constant $C_F>0$ depending only on $F$ with the following property.
For every $0<\varepsilon\le1$, there is a $\delta>0$ with
\[
 \delta^{-1}\le A_{h(F)}\big(C_F\log(2/\varepsilon)\big)
\]
such that any $n$-vertex $r$-graph with at most $\delta n^{v(F)}$ labelled copies of $F$ can be made $F$-free by deleting at most $\varepsilon n^r$ edges.
\end{theorem}

\noindent\textbf{Remarks.}
\begin{itemize}

	\item 
Since $h(F)\le r$ and $A_j(t)\le A_{j+1}(t)$,
Theorem~\ref{t:main} implies~\eqref{eq:intro-ms-bound}
and recovers Fox's bound when $r=2$. In particular, taking
$F=K_4^{(3)}$ gives
$\delta^{-1}\le A_3(O(\log(2/\varepsilon)))$.
	
	\item For an $r$-graph $F$, Gishboliner and Shapira~\cite[Theorem~1]{GS} proved that $F$
 admits a polynomial removal bound if and only if
it is $r$-partite. Theorem \ref{t:main} gives improved bounds even for
non-$r$-partite hypergraphs. A simple analysis of chains in
$\D(E(F))$ gives
\[
 h(F)\le\min\{r,\Delta(F)\},\qquad
 h(F)\le1+\max_{e\ne e'}|e\cap e'|
 \quad (|E(F)|\ge2),
\]
where $\Delta(F)$ is the maximum  degree of $F$. For linear
hypergraphs, we have $h(F)\le2$, recovering the logarithmic tower
bound discussed in~\cite[Section~6.5]{CF}; see also~\cite{KNRS}.

	\item 
	Bounded maximum degree suffices to bound the Ackermann
level independently of $r$. For example, fix $q\ge3$ and $t\ge q+2$. Let $r=\binom{t-1}{q-1}$ and $F_{q,t}$
be the $r$-graph on  $\binom{[t]}q$ with edges
\[
 e_i=\{A\in\tbinom{[t]}q:i\in A\},\qquad i\in[t].
\]
Then $\Delta(F_{q,t})=q$ and so 
$h(F_{q,t})\le q$. A simple double-counting argument shows that if
$q\nmid t$, then $F_{q,t}$ is not $r$-partite. Theorem~\ref{t:main} gives $ \delta^{-1}\le A_q(O_{F_{q,t}}(\log(2/\varepsilon))).$ 
However, for fixed $q$, $r$ tends to infinity as
$t\to\infty$, while the Ackermann level remains
bounded by $q$.

\end{itemize}

\subsection{A product-space inequality}

The main ingredient in the proof of Theorem~\ref{t:main}
is a weighted counting inequality. To motivate it, suppose
that an $n$-vertex $r$-graph $G$ cannot be made $F$-free by
deleting at most $\varepsilon n^r$ edges. Let $\mathcal C$
be a maximal family of edge-disjoint copies of $F$ in $G$.
By maximality, deleting all edges of the copies in $\mathcal C$
makes $G$ $F$-free, and hence $|\mathcal C|>\alpha n^r$,
where $\alpha=\varepsilon/|E(F)|$.

For each $C\in\mathcal C$, fix an embedding
$\phi_C\colon V(F)\to V(G)$ with image $C$.
Let $P$ be the uniform distribution on these embeddings
and $U$ the uniform distribution on $V(G)^{V(F)}$.
For each $e\in E(F)$, let $P_e$ and $U_e$ denote the
corresponding marginal distributions.
Since the copies in $\mathcal C$ are edge-disjoint,
their restrictions to $e$ are pairwise distinct.
Thus, for every $z\in V(G)^e$,
\[
 P_e(z)\le\frac{1}{|\mathcal C|}
 <\frac{1}{\alpha n^r}=\alpha^{-1}U_e(z).
\]
Moreover, every tuple $x\in V(G)^{V(F)}$ satisfying
$x_e\in\supp P_e$ for all $e\in E(F)$ maps edges of $F$
to edges of $G$. Thus, apart from ensuring injectivity,
our task reduces to bounding the $U$-probability of
this event from below.

We establish the following inequality in a general
product-space setting.
Let $\F$ be a nonempty antichain of nonempty subsets
of a finite set $V$. 
Set $\D=\D(\F)$, $N=|\D|$ and $h=h(\F)$. For each $v\in V$, let $\Omega_v$ be a nonempty finite set
equipped with a probability distribution $U_v$ of full support.
For $S\subseteq V$, write
$\Omega_S=\prod_{v\in S}\Omega_v$, where
$\Omega_\emptyset$ is a singleton.
Set $\Omega=\Omega_V$ and
$U=\bigotimes_{v\in V}U_v$.
For $x\in\Omega$, let $X_S(x)=x_S$ denote its restriction to
the coordinates in $S$.  For a probability distribution $\pi$ on $\Omega$, denote
its marginal on $\Omega_S$ by $\pi_S$.
We write $\supp\pi$ for the support of a probability
distribution $\pi$.
Whenever $T\subseteq S$, we naturally regard functions
and events on $\Omega_T$ as functions and events on $\Omega_S$
depending only on the coordinates in $T$.

\begin{theorem}\label{t:product}
Let $B\ge1$ and let $P$ be a probability distribution on
$\Omega$ such that $P_e(z)\le B U_e(z)$ for  every $e\in\F$  and  $z\in\Omega_e$.
For each $e\in\F$, define $f_e\colon\Omega_e\to[0,1]$ by $f_e(z)=P_e(z)/(B U_e(z))$. 
Then
\[
 \EE_U\prod_{e\in\F}f_e(X_e)
 \ge\frac{1}{A_h(512N^4\log(2B))}.
\]
In particular,
\[
 U\bigl(X_e\in\supp P_e\text{ for every }e\in\F\bigr)
 \ge\frac{1}{A_h(512N^4\log(2B))}.
\]
\end{theorem}

The last assertion of Theorem \ref{t:product} follows from
$0\le f_e\le\ind_{\supp P_e}$ for every $e\in\F$.
The assumption that the edge marginals arise from a common
distribution $P$ is essential, as the individual marginal
bounds alone do not guarantee a positive product expectation.

To deduce Theorem~\ref{t:main}, we use a random partition
of $V(G)$ to ensure that the resulting edge-preserving
maps are injective on the nonisolated vertices of $F$.
Replacing the family of edge-disjoint copies by a fractional
packing allows us to extend the argument to edge-coloured
nonuniform hypergraphs, yielding the following corollary.

We allow hypergraphs with edges of different sizes, possibly
containing one another, and assign each edge a colour from
a fixed finite palette. A labelled copy of an edge-coloured
hypergraph $F$ in $G$ is an injection from $V(F)$ to $V(G)$
mapping each edge to an edge of the same colour.
For a set $D$ of edges of an $n$-vertex hypergraph, define
its deletion cost by $ \sum_{a\in D}n^{-|a|}.$ 
Related formulations of the removal lemma can be found
in~\cite[Theorem~1.13]{TaoFinite}
and~\cite[Theorem~4.1]{Ishi}.

\begin{corollary}\label{c:colour}
Let $F$ be an edge-coloured hypergraph on $w$ vertices
with at least one edge, and let $\mathcal M$ be the family
of its inclusion-maximal edges. Set
$m=|\mathcal M|$, $N=|\D(\mathcal M)|$ and $h=h(\mathcal M)$.
For every $0<\varepsilon\le1$, any $n$-vertex edge-coloured
hypergraph containing at most $\delta n^w$ labelled copies
of $F$ can be made $F$-free by deleting edges of total cost
at most $\varepsilon$, where
\[
 \delta^{-1}
 =A_h\bigl(512N^4\log(4mw^{2w}/\varepsilon)\bigr).
\]
\end{corollary}

Note that the Ackermann level depends only on the
intersection structure of the inclusion-maximal edges,
since the marginal distributions on these edges already
encode the colour constraints on their subedges.
Coloured removal lemmas of this type play an important
role in establishing removal lemmas for systems of
linear equations~\cite{ShGreen,KSV,KSVgroups}.

\subsection{Outline of the proof}

We briefly describe the proof of Theorem~\ref{t:product}.
In Fox's proof, if there are too few copies of $F$, then
one can refine a vertex partition to obtain a relative
density defect and hence an entropy increment. For
hypergraphs, a difficulty arises already for $F=K_4^{(3)}$:
conditioning on labels associated with pairs not contained
in a triple can change the distribution on that triple.

For example, let $U$ be uniform on $[s]^4$, where $s\ge2$. Impose the event $b=\{x_1=1\text{ or }x_4=1\}$ on the pair $\{1,4\}$, leaving all other labels constant. For the triple $J=\{1,2,3\}$, no nontrivial constraint lies within $J$; the local conditional distribution is therefore $U_J$. However, for $D=\{x_1=1\}$,
\[
 U_J(D)=\frac1s,\qquad U(D\mid b)=\frac{s}{2s-1}.
\]
In particular the two laws have identical support on $J$ but differ in their probabilities. In a graph partition into vertex classes such a discrepancy cannot occur: conditioning on the classes of independent coordinates preserves the product structure.

To overcome this difficulty, we proceed by refinement on
the family $\D$. For $h\ge2$, the level of a proper edge
intersection $S$ is the maximum length of a chain in $\D$
ending at $S$, while each edge is assigned level $h$.
Every proper intersection carries a label, and the labels
on strict subsets of $S$ induce a partition $\B_S$ of
$\Omega_S$. The proof has three steps.

\smallskip
\noindent\emph{Step 1. Finding the first failure.}
Global conditioning fixes all observed labels up to a given
level, whereas local conditioning on $S$ fixes only labels
supported in $S$. On a set of sufficiently large $P$-mass,
the observed labels and edge factors have positive local
conditional probabilities or means above prescribed thresholds.
If the product expectation is too small, we locate the first
level at which a joint conditional probability is too small,
or a global conditional expectation differs substantially
from its local counterpart. If neither occurs below the top,
the deficit in the product expectation yields a relative
density defect on an edge.

\smallskip
\noindent\emph{Step 2. Refining on strict intersections.}
Sampling the coordinates outside $S$ turns each factor on
$T$ not containing $S$ into a function on $S\cap T$.
The sampling lemma (Lemma~\ref{l:sample}) uses this observation
to approximate a particular product expectation by adding
labels on strict intersections. Because all earlier-level
comparisons hold, the first failure can be converted into a
local witness (Lemma~\ref{l:witness}), with a relative
density defect at the top level or a fluctuation in a
conditional label probability at a lower level.

\smallskip
\noindent\emph{Step 3. Bounding the number of refinements.}
At the top level we use the entropy potential
\[
 \Phi=\sum_{e\in\F}\KL(P_e^{\B_e}\Vert U_e^{\B_e}),
\]
where $\KL$ is relative entropy and the superscripts denote
laws induced on partition cells. For $d_e=\EE_{U_e}[f_e\mid\B_e]$,
\[
 \KL(P_e^{\B_e}\Vert U_e^{\B_e})
 =\log B+B\EE_{U_e}[d_e\log d_e],
\]
with $0\log0=0$. This is a normalized version of the
mean entropy density in Fox's proof. Marginal domination
gives $0\le\Phi\le|\F|\log B$, while each top-level
refinement increases $\Phi$ by at least $1/(64N^3)$. Thus
there are at most $O_{\F}(\log(2B))$ top-level steps.
At lower levels the potentials are squared $L^2$ norms of
conditional label probabilities. A higher-level step may
change the labels themselves, so the lower-level energies
need not increase globally. Instead we work within blocks
in which the labels at the level under consideration are fixed.
Crucially, the gain at a given level depends only on the
complexity at that level and above, not on the complexity
below it. An induction bounds the growth of complexity
within each block below the top by an $A_{h-1}$-type function;
iterating this bound only logarithmically many times yields
$A_h(O_{\F}(\log(2B)))$.

The main difference from the hypergraph regularity method
is that we refine only when the required product expectation
is too small, and only on strict intersections. This gives
the dependence on $h$ and avoids a separate regularity
and counting lemma.

In Section~\ref{sec:local} we establish the sampling and
witness lemmas; in Section~\ref{sec:iteration} we bound
the refinement process and deduce the removal theorems.

\section{Sampling and local increments}\label{sec:local}

We work throughout in the setting of Theorem~\ref{t:product}.
The purpose of this section is to show that a small product expectation forces a useful refinement at some level of the intersection family. We first establish an approximation result which permits refinements supported only on strict intersections. We then use it to convert a failure of conditional compatibility, or a counting defect at the top level, into a quantitative local witness. The global iteration is deferred to Section~\ref{sec:iteration}.
Empty products are taken to be one. Positive real arguments are rounded up to
integers, and all logarithms are natural unless otherwise
stated. 

\subsection{Sampling on strict intersections}
For $S\subseteq V$, a function on $\Omega$ is $S$-measurable if it depends only on $X_S$.
Given partitions $\B$ and $\R$ of $\Omega_S$, write $\B\preceq\R$ if $\R$ refines $\B$, and denote by $[y]_{\B}$ the cell of $y\in\Omega_S$ in $\B$.
A \emph{bit} on $T\subseteq V$ is a function $\ell:\Omega_T\to\{-1,1\}$.
Adding bits $\ell_a$ on sets $T_a\subseteq S$ to a partition $\B$ of $\Omega_S$ yields the refinement $\R$ with cells
\[
 [y]_{\R}=\{z\in[y]_{\B}:\ell_a(z_{T_a})=\ell_a(y_{T_a})\text{ for every }a\}.
\]
For any partition $\R$ of $\Omega_S$, any function $u:\Omega_S\to\mathbb R$, and $L=[y]_{\R}$ with $y\in\Omega_S$, we have $\EE_{U_S}[u\mid\R](y)=\EE_{U_S}[u\mid L]=\sum_{z\in L}u(z)U_S(z)/U_S(L)$.

The following lemma approximates a single product expectation, not the individual factors in an arbitrary norm. The incomparability of the selected sets ensures that the information needed to replace a factor on $S_i$ is supported on proper subsets of $S_i$. This direction of refinement is essential for controlling the number of iterations later.

\begin{lemma}\label{l:sample}
Let $S_1,\ldots,S_t\in\D$ be pairwise incomparable with $t\ge1$.
For each $i\in[t]$, take a function $u_i:\Omega_{S_i}\to[0,1]$ and a partition $\B_i$ of $\Omega_{S_i}$.
Suppose $H$ is a product of $p\ge0$ functions with values in $[-1,1]$, each $T$-measurable for some $T\in\D$ containing none of $S_1,\ldots,S_t$.
For every $0<\xi\le1$, there exist refinements $\R_i$ of $\B_i$, each obtained by adding at most $(p+t)\lceil\xi^{-2}\rceil$ bits on sets $T\in\D$ with $T\subsetneq S_i$, such that the functions $g_i=\EE_{U_{S_i}}[u_i\mid\R_i]$ satisfy
\[
 \left|\EE_U\left[H\prod_{i=1}^t u_i\right]-\EE_U\left[H\prod_{i=1}^t g_i\right]\right|\le t\xi.
\]
\end{lemma}

\begin{proof}
We replace the factors one at a time, keeping the error of each replacement at most $\xi$. For the $i$th replacement we regard all the other factors, including those already replaced, as fixed. Write
\[
 H\prod_{\ell<i}g_\ell\prod_{\ell>i}u_\ell
   =\prod_{a=1}^d v_a(X_{T_a}),\qquad
 W(y)=\EE_U\left[\prod_{a=1}^d v_a(X_{T_a})\ \middle|\ X_{S_i}=y\right],
\]
where $d=p+t-1$, $T_a\in\D$ and $y\in\Omega_{S_i}$.
Each earlier $g_\ell$ is $S_\ell$-measurable and takes values in $[0,1]$. The incomparability assumption and the hypothesis on $H$ give $S_i\nsubseteq T_a$ for every $a$, and all $|v_a|\le1$.
By conditioning on $X_{S_i}$, the error of replacing $u_i$ is
$|\EE_{U_{S_i}}[(u_i-g_i)W]|$. It is therefore enough to find a refinement on which a good approximation to $W$ is measurable: the difference $u_i-g_i$ will be orthogonal to that approximation.

Draw $\eta\sim U_{V\setminus S_i}$, and for $y\in\Omega_{S_i}$ let $(y,\eta)$ be the tuple in $\Omega$ with projections $y$ on $S_i$ and $\eta$ on $V\setminus S_i$.
Put $z_{a,\eta}(y)=v_a((y,\eta)_{T_a})$.
Since $U$ is a product law, $W(y)=\EE_\eta\prod_{a=1}^d z_{a,\eta}(y)$. 
For fixed $\eta$, the external coordinates in each factor are frozen and only the coordinates in $S_i\cap T_a$ remain variable. This intersection is a strict subset of $S_i$ and belongs to $\D$ whenever it is nonempty; an empty intersection gives a constant factor.

To obtain finite-valued labels, we encode each sampled factor by a random bit whose expectation is that factor. Independently of $\eta$, draw independent uniform thresholds $\theta_1,\ldots,\theta_d\in[0,1]$ and set
\[
 \sigma_a(y)=2\ind_{\{\theta_a\le(1+z_{a,\eta}(y))/2\}}-1,\qquad
 Y(y)=\prod_{a=1}^d\sigma_a(y).
\]
Since $\EE[\sigma_a(y)\mid\eta]=z_{a,\eta}(y)$, the conditional independence of the thresholds gives $\EE[Y(y)\mid\eta]=\prod_{a=1}^d z_{a,\eta}(y)$, and hence $\EE Y(y)=W(y)$.
For fixed $\eta$ and $\theta_1,\ldots,\theta_d$, each nonconstant $\sigma_a$ is a bit on $S_i\cap T_a\in\D$, a proper subset of $S_i$.

Let $K=\lceil\xi^{-2}\rceil$, and take $K$ independent draws of $(\eta,\theta_1,\ldots,\theta_d)$ to form independent copies $Y_1,\ldots,Y_K$ of $Y$.
Put $\widehat W=K^{-1}\sum_{s=1}^K Y_s$.
For each fixed $y$, the $K$ independent products of bits have mean $W(y)$ and variance $1-W(y)^2$. Integrating the variance of their average with respect to $U_{S_i}$ gives
\[
 \EE\|W-\widehat W\|_{L^2(U_{S_i})}^2
 =K^{-1}\EE_{U_{S_i}}[1-W^2]\le K^{-1}\le\xi^2.
\]
Fix a realization with $\|W-\widehat W\|_{L^2(U_{S_i})}\le\xi$.
Each draw contributes at most $d$ nonconstant bits, so adding all nonconstant bits from the $K$ draws to $\B_i$ yields a refinement $\R_i$ using at most $dK\le(p+t)\lceil\xi^{-2}\rceil$ bits.
Set $g_i=\EE_{U_{S_i}}[u_i\mid\R_i]$.
On each cell of $\R_i$, every $Y_s$ is constant and $u_i-g_i$ has zero $U_{S_i}$-mean, so $\widehat W$ is constant on each cell and $\EE_{U_{S_i}}[(u_i-g_i)\widehat W]=0$.
Conditioning on $X_{S_i}$, and then applying Cauchy--Schwarz with $|u_i-g_i|\le1$, we obtain
\begin{align*}
    \left|\EE_U\left[(u_i-g_i)\prod_{a=1}^d v_a(X_{T_a})\right]\right|
 =\big|\EE_{U_{S_i}}[(u_i-g_i)(W-\widehat W)]\big|
 \le\|W-\widehat W\|_{L^2(U_{S_i})}\le\xi.
\end{align*}
By telescoping and the triangle inequality,
\[
 \left|\EE_U\left[H\prod_{i=1}^t u_i\right]-\EE_U\left[H\prod_{i=1}^t g_i\right]\right|
 \le\sum_{i=1}^t\left|\EE_U\left[(u_i-g_i)H\prod_{\ell<i}g_\ell\prod_{\ell>i}u_\ell\right]\right|
 \le t\xi.\qedhere
\]
\end{proof}

\subsection{The hierarchy of labels}
We now specify the quantities that will be refined. It is important to distinguish a label on a set $S$ from the partition of $\Omega_S$ induced by labels on its proper subsets: a step at the level of $S$ will refine the latter without changing the former.
Assume for the rest of this section that $h\ge2$, so $N\ge h\ge2$.
The level of $S\in\D\setminus\F$ is the largest number of sets in a strict chain in $\D$ ending at $S$.
This is at most $h-1$, since some $e\in\F$ strictly contains $S$.
Assign every $e\in\F$ level $h$, even if its longest chain is shorter.
Let $\D_j$ be the family of sets at level $j$, with $\D_h=\F$. Put $m_j=|\D_j|$ and $\D_{\le k}=\bigcup_{i=1}^k\D_i$, with $\D_{\le0}=\varnothing$.
Strict inclusion increases the level, so each $\D_j$ is an antichain. A chain of $h$ sets meets every level once; in particular, each $\D_j$ is nonempty. The minimal sets are at level one, and the maximal sets, namely the members of $\F$, are at level $h$. The highest-level factors $f_e$ will remain fixed throughout the proof.

For each $S\in\D\setminus\F$ fix an arbitrary finite-valued \emph{label} $C_S$ on $\Omega_S$.
Appending a bit $\ell$ on $T\in\D\setminus\F$ to $C_T$ replaces $C_T$ by $(C_T,\ell)$.
Put $q_j=\max_{S\in\D_j}|\operatorname{range}(C_S)|$ for $j<h$ and set $q_h=1$.
For $x\in\Omega$, $J\subseteq V$ and $0\le k<h$, let
\[
 b_{k,J}(x)=\{y\in\Omega_J:C_T(y_T)=C_T(x_T)
           \text{ for all }T\in\D_{\le k}\text{ with }T\subseteq J\},
 \qquad b_k(x)=b_{k,V}(x).
\]
In particular $b_{0,J}(x)=\Omega_J$. Each event contains $x_J$ and has positive $U_J$-probability.

For $S\in\D_j$, the partition $\B_S$ of $\Omega_S$ given by $[x_S]_{\B_S}=b_{j-1,S}(x)$ for $x\in\Omega$ records precisely the labels on proper subsets of $S$ in $\D$.
Thus a bit appended to $C_T$ is added to $\B_S$ exactly when $T\subsetneq S$. In particular, the partition does not explicitly record the label on $S$ itself, which may vary within one of its cells.

For $S\in\D_j$ with $j<h$ and $c\in\operatorname{range}(C_S)$, put
\[
 u_{S,c}=\ind_{\{C_S=c\}},\qquad d_{S,c}=\EE_{U_S}[u_{S,c}\mid\B_S].
\]
At the top level put $d_e=\EE_{U_e}[f_e\mid\B_e]$ for $e\in\F$. Write $d_{S,c}(L)$ and $d_e(L)$ for the values of these functions on a cell $L$.
For $x\in\Omega$ and $S\in\D_j$, let $L=[x_S]_{\B_S}$ and set
\[
 (u_S^x,p_S(x))=
 \begin{cases}
   (u_{S,c},d_{S,c}(L)), & j<h,\quad c=C_S(x_S),\\
   (f_S,d_S(L)), & j=h.
 \end{cases}
\]
In both cases $p_S(x)=\EE_{U_S}[u_S^x\mid L]$ depends only on $x_S$.
Below the top level the label $C_S(x_S)$ may vary within $L$, so $p_S(x)$ need not be constant on $L$.

We need local conditional means that are not too small. Rather than requiring this for every tuple, we use the original joint law $P$ to exclude exceptional tuples. The number of possible level-$j$ labels on any one set is at most $q_j$, so the total $U_S$-mass of low-probability labels inside a cell is bounded by $q_j$ times their probability threshold. At the top level, the same estimate follows directly from the likelihood ratio $f_e$.

Put $\tau_j=(8NBq_j)^{-1}$ and let $\mathcal T$ be the set of \emph{typical} tuples $x\in\Omega$ satisfying $p_S(x)\ge\tau_j$ for every $j\in[h]$ and $S\in\D_j$.
For $S\in\D_j$ with $j<h$, the bound $P_S\le BU_S$ gives
\[
 P(p_S<\tau_j)\le B\sum_{L\in\B_S}U_S(L)\sum_{c:\,d_{S,c}(L)<\tau_j}d_{S,c}(L)
 \le Bq_j\tau_j=\frac1{8N}.
\]
For $e\in\F$, we have $P_e(L)=BU_e(L)d_e(L)$, so
$P(p_e<\tau_h)=B\sum_{L:\,d_e(L)<\tau_h}U_e(L)d_e(L)\le B\tau_h=1/(8N)$.
A union bound over all $N$ sets gives
\[
 P(\mathcal T)\ge7/8.
\]
This conclusion is independent of the sizes of the coordinate spaces and holds for every current choice of labels.

\subsection{Conditional laws and approximation}
Fixing labels on overlapping sets produces a law which need not be a product law. We separate two ways of conditioning, and then explain how the product-space sampling lemma can still be used.
Fix $x\in\Omega$ and suppress $x$ in $b_k(x)$, $b_{k,J}(x)$, $u_S^x$ and $p_S(x)$.
Thus $p_S$ is now a scalar.
For $0\le k<h$ and $J\subseteq V$, we have $\ind_{b_{k,J}}=\prod_{T\in\D_{\le k}:\,T\subseteq J}u_T$, and we write $\mu_k=U(\,\cdot\mid b_k)$ and $\nu_{k,J}=U_J(\,\cdot\mid b_{k,J})$ for the global and local conditional laws.
The global law fixes all labels up to level $k$, whereas the local law uses only the labels supported within $J$. Thus $X_J(b_k)\subseteq b_{k,J}$, but even equality need not imply $(\mu_k)_J=\nu_{k,J}$: different points in $b_{k,J}$ can have different probabilities of extensions to $b_k$.
Indeed, in the tetrahedron example of Section~\ref{sec:intro}, take $\ind_b$ as the label on $\{1,4\}$ and all other labels constant.
For $x\in b$ we have $b_2=b$ and $X_J(b_2)=b_{2,J}$, yet $(\mu_2)_J(D)=s/(2s-1)\ne 1/s=\nu_{2,J}(D)$.

\hd{Conditional sampling}
Let $2\le j\le h$, $\varnothing\ne\mathcal I\subseteq\D_j$ and $b=b_{j-1}$.
Since strict inclusion increases the level, no $T\in\D_{\le j-1}$ contains any $S\in\mathcal I$, and in $\ind_b=\prod_{T\in\D_{\le j-1}}u_T$ each $T$ contributes one factor regardless of the number of bits in $C_T$.
Suppose $G:\Omega\to[-1,1]$ is such that $H=\ind_b G$ satisfies the hypothesis of Lemma~\ref{l:sample} for $\mathcal I$ with $p$ factors.
The key point is to perform sampling under the original product law $U$, not under $\mu_{j-1}$. Indeed, any conditional expectation under $\mu_{j-1}$ equals the corresponding $U$-expectation multiplied by $\ind_b$ and divided by $U(b)$. We therefore include $\ind_b$ among the test factors in the product expectation. To ensure a conditional error at most $\rho$, where $0<\rho\le1$, apply Lemma~\ref{l:sample} under $U$ to $(u_S)_{S\in\mathcal I}$ with partitions $\B_S$, $t=|\mathcal I|$ and $\xi=\rho U(b)/N$.
This yields refinements $\R_S$ of $\B_S$, each adding at most $(p+t)\lceil\xi^{-2}\rceil$ bits on sets $T\in\D$ with $T\subsetneq S$.
Putting $g_S=\EE_{U_S}[u_S\mid\R_S]$ and dividing the bound of Lemma~\ref{l:sample} by $U(b)$ gives
\begin{align}\label{eq:cond-sample}
    \left|\EE_{\mu_{j-1}}\left[G\left(\prod_{S\in\mathcal I}u_S-\prod_{S\in\mathcal I}g_S\right)\right]\right|
 \le\frac{t\xi}{U(b)}\le\rho.
\end{align}

\subsection{The first failure and local witnesses}
For a typical tuple, one might hope that the successive joint probabilities of its labels are comparable to products of their local conditional probabilities and that the global and local laws have similar means. We do not establish these properties simultaneously. Instead, we locate their first failure. If the first failure is at level $j$, we will use the successful comparisons below $j$ to find a useful refinement on a set of level $j$. If all comparisons hold below the top, a small value of the target product expectation forces a relative density defect at the top.

The following thresholds are chosen so that discrepancies at successive levels can be compared.
Define $a_k$ and $\gamma_k$ by
\[
 a_k=\prod_{i=1}^k\frac{\tau_i^{m_i}}2\quad(0\le k<h),\qquad
 \gamma_k=\frac1{8N}\prod_{i=k+1}^{h-1}\frac{\tau_i^{m_i}}{16N}\quad(1\le k<h).
\]
If $U(b_i\mid b_{i-1})\ge\tau_i^{m_i}/2$ for $i=1,\ldots,k$, then $U(b_k)\ge a_k$.
The threshold $\gamma_k$ controls the discrepancy between global and local conditional means at level $k$. Its choice ensures the relation
\[
 \gamma_j\tau_j^{m_j}=16N\gamma_{j-1}\qquad(2\le j<h),
\]
which compensates for conditioning on the labels at the next level.
Put $M=(\tau_h/2)^{m_h}$ and $d_*=a_{h-1}M/8$. Here $M$ is a lower bound for the product of the top-level conditional means if each remains at least half its old value, and $a_{h-1}$ is a lower bound for the probability of the global lower-level cell provided all the probability comparisons hold.
To track the label counts, set
\[
 Q_0=2^{100N^2}\lceil B\rceil,\qquad
 Q_{\ge j}=Q_0\prod_{i=j}^{h-1}q_i\quad(1\le j\le h),\qquad Q=Q_{\ge1}.
\]
The quantity $Q$ measures overall label complexity. Its truncated version $Q_{\ge j}$ records only levels $j$ and above. The crucial feature is that for $2\le j\le h$, both $\gamma_{j-1}$ and $Q_{\ge j}$ stay fixed when only labels below level $j$ change. We will exploit this to bound the number of level-$j$ steps independently of how much lower-level complexity has grown.

Let $2\le j\le h$ and $S\in\D_j$, and put $L=b_{j-1,S}=[x_S]_{\B_S}$.
A pair $(S,\R)$ is a \emph{witness} for $x$ if $\R$ is obtained from $\B_S$ by adding at most $Q^{14N}$ bits on sets $T\in\D$ with $T\subsetneq S$, and the function $g=\EE_{U_S}[u_S\mid\R]$ satisfies
\begin{equation}\label{eq:witness}
 \begin{aligned}
 \EE_{U_S}[|g-p_S|\mid L]&\ge\gamma_{j-1} &&\text{if }j<h,\\
 U_S(g<p_S/2\mid L)&\ge 1/(4N) &&\text{if }j=h.
 \end{aligned}
\end{equation}
Since $\B_S\preceq\R$, we have $\EE_{U_S}[g\mid L]=\EE_{U_S}[u_S\mid L]=p_S$.
We associate with each witness a choice of at most $Q^{14N}$ such bits generating $\R$ over $\B_S$. The two conditions in \eqref{eq:witness} serve different purposes. Below the top the absolute fluctuation entails a gain in quadratic energy. At the top a relative density loss entails an entropy gain independent of the old density; an absolute fluctuation bound alone would not give the desired logarithmic number of top-level steps.

\begin{lemma}\label{l:witness}
If $\EE_U\prod_{e\in\F} f_e<d_*$, every typical tuple has a witness.
\end{lemma}

\begin{proof}
Fix $x\in\mathcal T$ throughout. All events and selected label indicators in the proof refer to this tuple, and in particular each $p_S$ is a scalar.

\emph{Step 1: Choose the first failure.}
At each level $1\le k<h$ consider the probability comparison
\begin{equation}\label{eq:ratios}
 \mu_{k-1}(b_k)=U(b_k\mid b_{k-1})\ge\tau_k^{m_k}/2 .
\end{equation}
A \emph{level-$k$ test} is a pair $(J,Z)$ with $J\in\D$ and $Z:\Omega_J\to[-1,1]$ satisfying
\begin{equation}\label{eq:contrast}
 \EE_{\nu_{k,J}}Z=0,\qquad |\EE_{\mu_k}Z|>\gamma_k .
\end{equation}
The first condition centers the test function under the local law, so the second measures a discrepancy of the global law from the local one. The index $k$ refers to the labels fixed by conditioning, not to the level of $J$.

Let
\[
 j=\min\bigl(\{h\}\cup
 \{k\in[h-1]:\text{\eqref{eq:ratios} fails at $k$ or a level-$k$ test exists}\}\bigr).
\]
The members of $\D_1$ are minimal and pairwise disjoint, by closure of $\D$ under nonempty intersections. Moreover, each $J\in\D$ contains every member of $\D_1$ that it meets. Consequently, $b_1$ is an intersection of independent events on disjoint coordinate sets, and conditioning on those outside $J$ does not affect the marginal on $J$. Thus
\[
 U(b_1)=\prod_{S\in\D_1}p_S\ge\tau_1^{m_1},
 \qquad (\mu_1)_J=\nu_{1,J}\quad(J\in\D).
\]
There is therefore no failure at level one, and $j\ge2$.

Put $b=b_{j-1}$ and $\gamma=\gamma_{j-1}$. By the minimality of $j$, every probability comparison up to level $j-1$ holds, giving $U(b)\ge a_{j-1}$. Also, there is no level-$(j-1)$ test. By applying this fact to $Z=Y-\EE_{\nu_{j-1,J}}Y$ for $Y:\Omega_J\to[0,1]$, we obtain
\begin{equation}\label{eq:local-comparison}
 \big|\EE_{\mu_{j-1}}Y-\EE_{\nu_{j-1,J}}Y\big|\le\gamma
 \qquad(J\in\D,\ 0\le Y\le1).
\end{equation}
This comparison lets us transfer a global estimate on a single coordinate set to its local conditional law. For signed functions taking values in $[-1,1]$ and having local mean zero, the same bound follows directly from the absence of a test.

\emph{Step 2: If $j=h$, find a relative density defect.}
All comparisons below the top hold. By nonnegativity and $U(b)\ge a_{h-1}$,
\[
 \EE_{\mu_{h-1}}\prod_{e\in\F} f_e
 \le\frac{\EE_U\prod_{e\in\F}f_e}{U(b)}
 <\frac{d_*}{a_{h-1}}=M/8.
\]
Apply \eqref{eq:cond-sample} with $\mathcal I=\F$, $G=1$ and $\rho=M/8$, obtaining $\R_e$ and $g_e=\EE_{U_e}[f_e\mid\R_e]$. This gives $\EE_{\mu_{h-1}}\prod_e g_e<M/4$.

Put $D_e=\{g_e<p_e/2\}$. On the event $\bigcap_e D_e^c$ all the refined means are at least half their old values, and typicality gives $\prod_e g_e\ge(\tau_h/2)^{m_h}=M$. Hence
\[
 M\,\mu_{h-1}\Big(\bigcap_e D_e^c\Big)
 \le\EE_{\mu_{h-1}}\prod_e g_e<M/4.
\]
It follows that $\mu_{h-1}(\bigcup_e D_e)>3/4$, so some $e$ has $\mu_{h-1}(D_e)>3/(4N)$. The event $D_e$ is $e$-measurable. By \eqref{eq:local-comparison} for its indicator and $\gamma_{h-1}=1/(8N)$,
\[
 U_e(D_e\mid b_{h-1,e})
 =\nu_{h-1,e}(D_e)>3/(4N)-\gamma_{h-1}
 =5/(8N)>1/(4N).
\]
This is exactly the top-level witness condition in \eqref{eq:witness}.

\emph{Step 3: If $j<h$, express the failure as a product discrepancy.}
In this case we have $16N\gamma=\gamma_j\tau_j^{m_j}$. For a family $\mathcal I\subseteq\D_j$ and a function $G$ to be specified, define
\[
 \Lambda=\EE_{\mu_{j-1}}\left[G\prod_{S\in\mathcal I}u_S\right],
 \qquad
 \Lambda_0=(\EE_{\mu_{j-1}}G)\prod_{S\in\mathcal I}p_S.
\]
The quantity $\Lambda_0$ is what results from replacing each selected label indicator by its old local mean. We choose the product so that the first failure forces $|\Lambda-\Lambda_0|$ to be large.

If \eqref{eq:ratios} fails at $j$, take $\mathcal I=\D_j$ and $G=1$. On the cell $b$, the product of these indicators is exactly the indicator of the observed level-$j$ labels, so $\Lambda=\mu_{j-1}(b_j)$. Typicality and the failed comparison give
\[
 \Lambda_0-\Lambda>\tau_j^{m_j}/2\ge8N\gamma,
\]
where the last inequality uses $\gamma_j\le1$.

Otherwise \eqref{eq:ratios} holds at $j$ and there is a level-$j$ test $(J,Z)$. We separate the level-$j$ constraints within $J$ from those not wholly supported in $J$: take
\[
 \mathcal I=\{S\in\D_j:S\nsubseteq J\},\qquad
 G=\ind_{b_{j,J}}Z.
\]
The function $G$ is $J$-measurable, bounded in absolute value by one, and has mean zero under the previous local law because $b_{j,J}\subseteq b_{j-1,J}$ and the test is centered under $\nu_{j,J}$. More explicitly,
\[
 \EE_{\nu_{j-1,J}}G
 =\nu_{j-1,J}(b_{j,J})\EE_{\nu_{j,J}}Z=0.
\]
As no level-$(j-1)$ test exists, $|\EE_{\mu_{j-1}}G|\le\gamma$, giving $|\Lambda_0|\le\gamma$.

On the other hand, above the factor $\ind_b$ the event $b_{j,J}$ imposes precisely the level-$j$ labels supported within $J$, while the factors indexed by $\mathcal I$ impose the remaining ones. Thus
\[
 \ind_b G\prod_{S\in\mathcal I}u_S=\ind_{b_j}Z.
\]
The correlation with $Z$ under the global law is consequently related to $\Lambda$ by
\[
 |\Lambda|=\mu_{j-1}(b_j)|\EE_{\mu_j}Z|
 >\gamma_j\tau_j^{m_j}/2=8N\gamma.
\]
In both cases we have
\begin{equation}\label{eq:product-discrepancy}
 |\Lambda-\Lambda_0|\ge(8N-1)\gamma>0.
\end{equation}
In particular $\mathcal I$ is nonempty, because otherwise the two expressions would be equal. Our choice of $\mathcal I$ has the additional feature that $J$ contains none of its members, so in both cases $H=\ind_b G$ satisfies the hypotheses of conditional sampling.

\emph{Step 4: Detect a local fluctuation.}
Apply \eqref{eq:cond-sample} with $\rho=\gamma$ to the preceding product to obtain refinements $\R_S$ and conditional means $g_S$.
By \eqref{eq:product-discrepancy}, the refined product still differs substantially from the product obtained by using the old local means:
\[
 (8N-2)\gamma
 \le\left|\EE_{\mu_{j-1}}\left[G\left(
 \prod_{S\in\mathcal I}g_S-\prod_{S\in\mathcal I}p_S\right)\right]\right|
 \le\sum_{S\in\mathcal I}\EE_{\mu_{j-1}}|g_S-p_S|.
\]
For the second inequality, replace the factors $g_S$ by $p_S$ successively; every other factor and $|G|$ is at most one. Since $|\mathcal I|\le N$, some $S$ has $\EE_{\mu_{j-1}}|g_S-p_S|\ge(8-2/N)\gamma>2\gamma$. The function $|g_S-p_S|$ depends only on $S$ and takes values in $[0,1]$, so \eqref{eq:local-comparison} gives
\[
 \EE_{U_S}[|g_S-p_S|\mid b_{j-1,S}]
 =\EE_{\nu_{j-1,S}}|g_S-p_S|>\gamma.
\]
This gives the lower-level witness condition in \eqref{eq:witness}. The first-failure choice is essential here: without the comparison at level $j-1$, the global fluctuation would not imply a local refinement gain.

\emph{Step 5: Bound the number of bits.}
It remains to verify that the refinements in Steps 2 and 4 have the required complexity.
Since $\sum_i m_i=N$ and $\tau_i^{-1}\le Q_{\ge j}$ for $1\le j\le i\le h$, we have
\begin{equation}\label{eq:threshold-bounds}
 \begin{aligned}
 \gamma_{j-1}^{-1}&=8N(16N)^{h-j}\textstyle\prod_{i=j}^{h-1}\tau_i^{-m_i}
    \le Q_{\ge j}^{2N} &&(2\le j\le h),\\
 a_k^{-1}&=2^k\textstyle\prod_{i=1}^k\tau_i^{-m_i}\le Q^{2N} &&(0\le k<h),\\
 d_*^{-1}&=2^{h+2+m_h}\textstyle\prod_{i=1}^h\tau_i^{-m_i}\le Q^{3N}.
 \end{aligned}
\end{equation}
Indeed, $Q_0\ge8NB$ and $q_i\le\prod_{\ell=j}^{h-1}q_\ell$ for $j\le i<h$, proving the stated bound on $\tau_i^{-1}$ (also for $i=h$, since $q_h=1$). Each displayed numerical prefactor is at most $Q_0$, and the total multiplicity in each product is at most $N$. The truncated bound on $\gamma_{j-1}^{-1}$ uses only label counts at levels $j$ and above, a fact needed for the iteration.

In conditional sampling the number of factors satisfies $p+t\le\sum_{i\le j}m_i+1\le2N$. The extra factor accounts for the test function in Step 3; in the other cases it is unnecessary. The accuracy used there is $\xi=\rho U(b)/N$, where $\rho=M/8=d_*/a_{h-1}\ge d_*$ at the top and $\rho=\gamma_{j-1}$ otherwise. As $U(b)\ge a_{j-1}$, \eqref{eq:threshold-bounds} gives
\[
 \xi^{-1}\le NQ^{5N}\le Q^{6N}.
\]
Since $Q$ is an integer, each refinement uses at most $2N\lceil\xi^{-2}\rceil\le2NQ^{12N}\le Q^{14N}$ bits. All the bits lie on strict subsets of the witness set by the sampling lemma. This verifies both the local gain and the complexity requirement and completes the proof.
\end{proof}

\section{Proof of the main results}\label{sec:iteration}

We now combine the local witnesses into a refinement process, using a global entropy bound at the top level and energy bounds within blocks of lower-level steps. This gives the weighted inequality, from which we derive the removal results.

\subsection{Proof of the weighted inequality}

\begin{proof}[Proof of Theorem~\ref{t:product}]
If $B=1$, then $P_e=U_e$ and $f_e\equiv1$ for every $e\in\F$.
If $h=1$, the members of $\F$ are pairwise disjoint: otherwise a nonempty proper intersection would give a chain of length two. In this case $\D=\F$, so independence and $\EE_{U_e}f_e=B^{-1}$ give $\EE_U\prod_{e\in\F}f_e=B^{-N}$.
This suffices since $N\log_2 B\le512N^4\log(2B)$.
Assume henceforth that $B>1$ and $h\ge2$, so $N\ge h\ge2$.

\hd{Combining local witnesses}
Start with constant labels. The target product expectation under $U$ is fixed throughout; the threshold $d_*$ and the set of typical tuples depend on the current labels. Whenever $\EE_U\prod_{e\in\F}f_e<d_*$, Lemma~\ref{l:witness} supplies a witness for each $x\in\mathcal T$.
Let $E_S$ consist of those $x$ whose chosen witness has first component $S$.
Since $P(\mathcal T)\ge7/8$, some $S\in\D_j$, $2\le j\le h$, satisfies $P(E_S)\ge1/(2N)$.
A common choice of $S$ is crucial: we can then combine the witnesses across disjoint cells of a single partition. Let $\mathcal L=\{[x_S]_{\B_S}:x\in E_S\}$. The union of these cells contains $X_S(E_S)$ and hence has marginal mass at least $P(E_S)$. In particular,
\begin{equation}\label{eq:cellmass}
 \sum_{L\in\mathcal L}P_S(L)\ge P_S(X_S(E_S))\ge P(E_S)\ge1/(2N).
\end{equation}

For each $L\in\mathcal L$ choose $x^L\in E_S$ with $(x^L)_S\in L$ and retain its witness $(S,\R_L)$. Put
\[
 u_L=u_S^{x^L},\qquad
 p_L=p_S(x^L)=\EE_{U_S}[u_L\mid L],\qquad
 g_L=\EE_{U_S}[u_L\mid\R_L].
\]
For every $T\in\D$ with $T\subsetneq S$, append all the retained bits on $T$ to $C_T$ on the whole of $\Omega_T$.
This is a \emph{step at level $j$}.
It changes only labels below level $j$: the set $S$ itself retains its label (or its fixed factor $f_S$ at the top). This permits us to compare the conditional means of the same functions before and after the refinement. Primes denote the state after the step.
The new partition $\B'_S$ is the common refinement of the $\R_L$, so $\B_S\preceq\R_L\preceq\B'_S$ for every $L\in\mathcal L$.
Update the parameters and $\mathcal T$ after each step.

Each $\R_L$ splits $L$, since otherwise $g_L=p_L$ throughout $L$, contradicting \eqref{eq:witness} (at the top $p_L\ge\tau_h>0$). Since all partitions only refine, every step satisfies
\[
 \sum_{T\in\D}|\B_T|<\sum_{T\in\D}|\B'_T|\le\sum_{T\in\D}|\Omega_T|.
\]
Thus the process terminates, and at termination the target expectation is at least the final $d_*$. This argument proves termination only; its bound depends on the sizes of the spaces and is not sufficient for Theorem~\ref{t:product}. The remaining argument bounds the final threshold independently of those sizes.

A cell of $\B_S$ is determined by one value of each label on a proper subset of $S$ in $\D$. Consequently $|\mathcal L|\le|\B_S|\le\prod_{i<j}q_i^{m_i}\le Q^N$. A step therefore adds at most $|\mathcal L|Q^{14N}\le Q^{15N}$ bits. A bit can at most double the maximum number of label values at its level, so the product defining $Q$ can at most double per bit. This yields the single-step bound
\begin{equation}\label{eq:size}
 Q'\le Q\,2^{Q^{15N}}\le 2^{Q^{16N}}.
\end{equation}

\hd{Relative entropy: global control of the top level}
The top-level witnesses are relative density defects, so we measure progress using a potential whose gain remains substantial even if the pre-existing density is small. For a partition $\B$ of $\Omega_e$, write $P_e^\B,U_e^\B$ for the induced laws on its cells. We use the potential
\[
 \Phi=\sum_{e\in\F}\KL(P_e^{\B_e}\Vert U_e^{\B_e}),\qquad
 \KL(\pi\Vert\sigma)=\sum_{z:\,\pi(z)>0}\pi(z)\log\frac{\pi(z)}{\sigma(z)}
 \quad(\supp\pi\subseteq\supp\sigma).
\]
The bound $P_e(L)\le BU_e(L)$ on each cell implies $0\le\Phi\le m_h\log B$. The upper bound holds for every refinement, since each term is the expectation under $P_e^{\B_e}$ of a log-likelihood ratio bounded above by $\log B$. By the chain rule for relative entropy \cite{CT}, the gain on each edge $e$ in any step is
\[
 \sum_{L\in\B_e:\,P_e(L)>0}P_e(L)\,
 \KL\big(P_e^{\B'_e}(\,\cdot\mid L)\Vert U_e^{\B'_e}(\,\cdot\mid L)\big)\ge0,
\]
where the conditional laws are on the new cells contained in $L$. Thus even lower-level steps cannot decrease this potential. We now show that a top-level step necessarily makes it increase by a fixed amount.

In a step at level $h$ with $S=e$, we have $u_L=f_e$ and $p_L=d_e(L)\ge\tau_h$ for every $L\in\mathcal L$, so $P_e(L)=B U_e(L)p_L>0$.
The event $D_L=L\cap\{g_L<p_L/2\}$ is a union of cells of $\R_L$, hence also of $\B'_e$.
By \eqref{eq:witness} and $P_e(z)=B U_e(z)f_e(z)$,
\[
 t_L=U_e(D_L\mid L)\ge\frac1{4N},\qquad
 s_L=P_e(D_L\mid L)=\frac{\EE_{U_e}[f_e\ind_{D_L}\mid L]}{p_L}
 =\frac{\EE_{U_e}[g_L\ind_{D_L}\mid L]}{p_L}\le\frac{t_L}{2}.
\]
The relative density defect has therefore become a discrepancy between conditional $P_e$-mass and $U_e$-mass, with $s_L\le t_L/2$ regardless of the size of $p_L$. The equality $\EE_{U_e}[g_L\mid L]=p_L>0$ ensures $t_L<1$.
By the chain rule, grouping the new cells in $L$ according to membership in $D_L$ cannot increase the divergence.
The resulting Bernoulli laws have relative entropy at least $2(s_L-t_L)^2$, with $t_L-s_L\ge t_L/2\ge1/(8N)$.
Indeed, for fixed $0<t<1$ the binary divergence $s\log(s/t)+(1-s)\log((1-s)/(1-t))$ and its first derivative in $s$ vanish at $s=t$.
Its second derivative is $1/(s(1-s))\ge4$ on $(0,1)$, and the endpoints follow by continuity.
Summing these conditional gains over the cells with witnesses and using their total $P_e$-mass in \eqref{eq:cellmass}, we obtain
\[
 \Phi'-\Phi\ge2\sum_{L\in\mathcal L}P_e(L)(t_L-s_L)^2
 \ge 2\cdot\frac1{2N}\left(\frac1{8N}\right)^2=\frac1{64N^3}.
\]

\hd{Quadratic energy: control within lower-level blocks}
For the lower levels we need a different potential. The witnesses are now absolute fluctuations of conditional label probabilities, so their squares provide a natural measure of progress. A single energy cannot be used over the entire iteration, since a step above level $j$ may change the very labels whose conditional means we are measuring. Instead, fix $2\le j<h$ and restrict attention to a block of steps all at levels at most $j$.
In any block $I$ of consecutive steps at levels at most $j$, the labels $C_T$ for $T\in\D_j$ stay fixed while the partitions $\B_T$ may be refined.
Thus the functions $u_{T,c}$ stay fixed while their conditional means $d_{T,c}$ are updated.
Define
\[
 \Psi_j=\sum_{T\in\D_j}\sum_{c\in\operatorname{range}(C_T)}
          \|d_{T,c}\|_{L^2(U_T)}^2.
\]
For each $T$, the conditional means of its label indicators are nonnegative and sum to one. Their squared sum is at most one, yielding $0\le\Psi_j\le m_j$, independently of the number of labels.
At each step in $I$, $\EE_{U_T}[d'_{T,c}\mid\B_T]=d_{T,c}$, so the cross term vanishes on each old cell and
\[
 \Psi'_j-\Psi_j=\sum_{T\in\D_j}\sum_{L\in\B_T}U_T(L)
 \sum_c\EE_{U_T}\big[(d'_{T,c}-d_{T,c})^2\mid L\big]\ge0.
\]

In a step at level $j$ with chosen set $S$, put $c_L=C_S((x^L)_S)$ for $L\in\mathcal L$.
Then $u_L=u_{S,c_L}$ and $p_L=d_{S,c_L}(L)$.
Since $\B_S\preceq\R_L\preceq\B'_S$, we have $\EE_{U_S}[d'_{S,c_L}\mid\R_L]=g_L$.
By conditional Jensen's inequality and \eqref{eq:witness},
\[
 \EE_{U_S}[(d'_{S,c_L}-p_L)^2\mid L]
 \ge\EE_{U_S}[(g_L-p_L)^2\mid L]
 \ge\big(\EE_{U_S}[|g_L-p_L|\mid L]\big)^2\ge\gamma_{j-1}^2.
\]
Although the selected label value $c_L$ can differ from cell to cell, the energy sums over all label values in every old cell. Retaining only the corresponding term in each cell is therefore valid. Using $P_S\le BU_S$ and \eqref{eq:cellmass} gives
\[
 \Psi'_j-\Psi_j\ge\gamma_{j-1}^2\sum_{L\in\mathcal L}U_S(L)
 \ge\frac{\gamma_{j-1}^2}{2NB}.
\]
The crucial point is that the gain depends on $\gamma_{j-1}$, which does not depend on the counts of labels below level $j$.

\hd{Counting steps and bounding the nested iteration}
We now have an upper bound on the total top-level gain and, separately, an upper bound on the usable energy at each lower level within a block. The key to keeping the Ackermann level equal to $h$ is to count the steps at level $j$ using only the complexity at levels $j$ and above. The number of lower-level steps may be much larger, but it will be bounded recursively.
Let $s_h$ count all steps at level $h$, and let $s_j(I)$ count those at level $j$ in a block $I$ as above.
Throughout $I$ the labels at levels $j$ and above are fixed, so $Q_{\ge j}$ and $\gamma_{j-1}$ are constant.
Dividing the potential bounds by the respective gains gives
\begin{equation}\label{eq:counts}
 s_h\le64N^3m_h\log B,\qquad s_j(I)\le\frac{2NBm_j}{\gamma_{j-1}^2}\le Q_{\ge j}^{5N}\quad(2\le j<h).
\end{equation}
The last inequality uses $\gamma_{j-1}^{-2}\le Q_{\ge j}^{4N}$ from \eqref{eq:threshold-bounds} and $2NBm_j\le Q_{\ge j}^{N}$. In particular, top-level steps are bounded in number by $64N^4\log B$, independently of every partition size.

For positive integers $j,t$ we have $A_j(t+1)\ge2A_j(t)$ and $A_j(t)\ge2^t$.
Both hold for $j=1$.
If $A_j(u)\ge2^u\ge2u$ for every positive integer $u$, then $A_{j+1}(t+1)=A_j(A_{j+1}(t))\ge2A_{j+1}(t)$, and $A_{j+1}(1)=2$ gives the second bound.

We next convert these step counts into a bound on the complexity growth. Let $Q_{\mathrm{in}}$ and $Q_{\mathrm{out}}$ denote the values of $Q$ at the start and end of a block. The claim is that, for every $1\le k<h$, a block of consecutive steps at levels at most $k$ increases the complexity by at most an $A_k$-type function:
\begin{equation}\label{eq:block}
 Q_{\mathrm{out}}\le A_k(Q_{\mathrm{in}}^{20N}).
\end{equation}
We prove this by induction on $k$. For $k=1$ there are no steps, so the claim is immediate.
For $k\ge2$, put $X=Q_{\mathrm{in}}$. The quantity $Q_{\ge k}$ is fixed throughout this block and is at most $X$, so \eqref{eq:counts} bounds the number $s$ of level-$k$ steps by $X^{5N}$. Separate these $s$ steps from the intervening blocks of steps at lower levels. There are at most $s+1$ such blocks, including the initial and final blocks, which may be empty. This decomposition is what permits induction without introducing an additional level for all lower-level steps together.

Write $A=A_{k-1}$ and let $A^{\circ\ell}$ denote its $\ell$-fold iterate, with $A^{\circ0}$ the identity.
Starting with an integer bound $Q\le Y$, $Y\ge Q_0$, a level-$k$ step gives $Q'\le2^{Y^{16N}}$ by \eqref{eq:size}, and a block below $k$ ends with $Q\le A(Y^{20N})$ by induction and monotonicity.
Since $20N\log_2 Y\le20N\sqrt Y\le Y$, we have $Y^{20N}\le 2^Y\le A(Y)$ and hence $2^{Y^{16N}}\le A(Y^{20N})\le A^{\circ2}(Y)$.
Thus either a single level-$k$ step or an entire intervening lower-level block can be bounded by two applications of $A=A_{k-1}$. Applying this estimate at most $2s+1$ times, then absorbing the starting value $X$ using $A^{\circ X}(2)\ge X$ and the identity $A^{\circ\ell}(2)=A_k(1+\ell)$, gives
\[
 Q_{\mathrm{out}}\le A^{\circ(4s+2)}(X)
 \le A_k(X+4s+3)\le A_k(X^{20N}),
\]
since $X+4X^{5N}+3\le X^{20N}$. This proves \eqref{eq:block}.

Finally, separate the entire process at its top-level steps. There are $s_h\le64N^4\log B$ such steps and at most $s_h+1$ blocks below $h$. We now use the stronger logarithmic bound on $s_h$ in place of the polynomial bound used in the induction. This is precisely where the logarithmic argument of the final Ackermann function arises.
Put $A=A_{h-1}$ and $u=\lceil\log_2 Q_0\rceil$. Initially all labels are constant, so $Q=Q_0$.
As above, \eqref{eq:size} and \eqref{eq:block} show that each such step or block replaces an integer bound $Y\ge Q_0$ on $Q$ by $A^{\circ2}(Y)$.
Writing $Q_{\mathrm{fin}}$ and $d_{*,\mathrm{fin}}$ for the final values of $Q$ and $d_*$, we obtain
$Q_{\mathrm{fin}}\le A^{\circ(4s_h+2)}(Q_0)$.
Since $A(Y)\ge2Y$, we have $Q_0\le A^{\circ u}(2)$.
It remains to translate the complexity bound into the target lower bound. The last inequality of \eqref{eq:threshold-bounds}, together with $Q_{\mathrm{fin}}^{3N}\le A(Q_{\mathrm{fin}})$ (as $Q_{\mathrm{fin}}\ge Q_0$), gives
\[
 d_{*,\mathrm{fin}}^{-1}\le Q_{\mathrm{fin}}^{3N}\le A(Q_{\mathrm{fin}})
 \le A^{\circ(u+4s_h+3)}(2)=A_h(u+4s_h+4).
\]
The initial-complexity contribution satisfies $u\le 100N^2+2+\log_2 B$, since $\lceil B\rceil\le2B$. Combining this with the bound on $s_h$ gives
\[
 u+4s_h+4\le6+100N^2+(1/\log 2+256N^4)\log B\le512N^4\log(2B).
\]
At termination $\EE_U\prod_{e\in\F}f_e\ge d_{*,\mathrm{fin}}\ge1/A_h(512N^4\log(2B))$.
\end{proof}

\hd{The tetrahedron as an illustration}
For the tetrahedron $K_4^{(3)}$ we have $(m_1,m_2,m_3)=(4,6,4)$ and $N=14$.
Between steps at level three, $q_2$ stays fixed, so \eqref{eq:counts} bounds the number of steps at level two independently of $q_1$.
By \eqref{eq:block}, each such block satisfies $Q_{\mathrm{out}}\le A_2(Q_{\mathrm{in}}^{20N})$.
There are $O(\log(2B))$ such blocks, giving the logarithmic argument of $A_3$.

\subsection{From the weighted inequality to removal}
Two issues must be addressed in applying the weighted estimate: edges of different sizes have different natural capacities, and a tuple satisfying all edge conditions need not be injective. A fractional packing handles the first, and an auxiliary random assignment of vertex roles handles the second.

\begin{proof}[Proof of Corollary~\ref{c:colour} and Theorem~\ref{t:main}]
Let $G$ be a host on $[n]$ in which destroying all copies of $F$ costs more than $\varepsilon$.
Then $n\ge w$.
Remove the isolated vertices of $F$ to obtain $F_0$.
Put $v=|V(F_0)|$, relabel its vertices by $[v]$ and keep $\mathcal M$ for its maximal edges.
After any deletions, every embedding of $F_0$ extends to one of $F$ by assigning the isolated vertices to distinct unused host vertices (there are enough since $n\ge w$). The minimum deletion cost is thus unchanged. The inclusion-maximal edges also remain unchanged, apart from the relabelling.

\emph{Step 1: construct a weighted packing with large total mass.}
We use only maximal edges to allocate capacities; an embedding whose maximal edges are certified also has all the required subedges. For $x\in[n]^v$ and $a\in E(F_0)$ write $x_a=(x_i)_{i\in a}$ for the projection and $x(a)=\{x_i:i\in a\}$ for its image set.
Initially give each host edge $A\in E(G)$ residual capacity $c(A)=n^{-|A|}$ and call it saturated when $c(A)=0$.
While some embedding $x$ of $F_0$ has $\min_{e\in\mathcal M}c(x(e))>0$, choose one and set
\[
 \omega_x=\min_{e\in\mathcal M}c(x(e)),\qquad
 c(x(e))\gets c(x(e))-\omega_x\quad(e\in\mathcal M).
\]
Injectivity makes the images $x(e)$ distinct, so capacities stay nonnegative and each step saturates at least one new edge.
Set $\omega_x=0$ for unchosen tuples and $W=\sum_x \omega_x$.
At termination, the load on each $A\in E(G)$ is $\lambda_A=\sum_x \omega_x\sum_{e\in\mathcal M}\ind_{\{x(e)=A\}}=n^{-|A|}-c(A)\le n^{-|A|}$, and every embedding sends some maximal edge to a saturated edge.
Thus the saturated edges meet every embedding of $F_0$ and form a valid deletion set. As the assumed minimum deletion cost exceeds $\varepsilon$, and each embedding sends precisely $m$ maximal edges to distinct host edges, deleting the set $\mathcal A$ of saturated edges gives
\[
 \varepsilon<\sum_{A\in\mathcal A}n^{-|A|}
 =\sum_{A\in\mathcal A}\lambda_A\le\sum_{A\in E(G)}\lambda_A=mW.
\]

\emph{Step 2: enforce distinct vertex roles.}
A tuple can have the correct restrictions on every maximal edge and still identify vertices which lie in no common edge. To prevent this, we assign each host vertex a single role and restrict the packing to embeddings respecting those roles. Choose $\chi:[n]\to[v]$ uniformly at random and put
\[
 I_\chi(x)=\prod_{i=1}^v\ind_{\{\chi(x_i)=i\}},\qquad W_\chi=\sum_x \omega_xI_\chi(x).
\]
Every $x$ with $\omega_x>0$ is injective. Its $v$ images receive independent random roles, so it survives with probability $v^{-v}$. Linearity of expectation gives $\EE_\chi W_\chi=v^{-v}W$.
Fix $\chi$ with $W_\chi\ge v^{-v}W$ and set $P(x)=\omega_x I_\chi(x)/W_\chi$ on $[n]^v$.
In Theorem~\ref{t:product} take $V=[v]$, $\F=\mathcal M$, $\Omega_i=[n]$ for $i\in[v]$ and $U$ uniform on $[n]^v$.
\emph{Step 3: verify marginal domination and count embeddings.}
The weights of all embeddings realizing a prescribed edge projection are bounded by the capacity of the corresponding host edge. For $e\in\mathcal M$ and $z\in\supp P_e$, some embedding $x\in\supp P$ satisfies $x_e=z$, so $A=\{z_i:i\in e\}\in E(G)$ has size $|e|$.
Thus
\[
 W_\chi P_e(z)\le\sum_{x:\,x_e=z}\omega_x\le\lambda_A\le n^{-|e|}=U_e(z).
\]
Hence $P_e\le BU_e$ with $B=1/W_\chi<mv^v/\varepsilon$, and summing over $z$ gives $B\ge1$.

If $x_e\in\supp P_e$ for all $e\in\mathcal M$, then $\chi(x_i)=i$ for all $i$, since $\bigcup_{e\in\mathcal M}e=[v]$.
Thus $x$ is injective: two distinct indices cannot be the same host vertex, because that vertex would have to receive both roles. Each edge $a$ of $F_0$ lies in some $e\in\mathcal M$, and an embedding witnessing $x_e\in\supp P_e$ agrees with $x$ on all of $e$, hence certifies that $x(a)\in E(G)$ has the prescribed colour. These witnessing embeddings need not coincide.
Writing $\operatorname{Emb}(F_0,G)$ for the set of colour-preserving embeddings, we therefore have $\bigcap_{e\in\mathcal M}X_e^{-1}(\supp P_e)\subseteq\operatorname{Emb}(F_0,G)$.
\emph{Step 4: restore the isolated vertices and absorb the extension factor.}
Put $t=512N^4\log(2B)$ and $T=512N^4\log(4mw^{2w}/\varepsilon)$. We use the slightly larger argument $T$ to absorb the loss arising from extending embeddings of $F_0$ to embeddings of $F$ and to ensure a strict inequality for the removal statement.
Theorem~\ref{t:product} gives at least $n^v/A_h(t)$ embeddings of $F_0$.
Each has $\prod_{i=v}^{w-1}(n-i)\ge(n/w)^{w-v}$ extensions to $F$, since $n-w+1\ge n/w$.
As $B<mv^v/\varepsilon$ and $v\le w$,
\[
 T-t>512N^4\log(2w^w)\ge1+(w-v)\log_2w.
\]
Thus $\lceil T\rceil-\lceil t\rceil>T-t-1\ge(w-v)\log_2 w$.
Since $A_h(u+1)\ge2A_h(u)$ for positive integers $u$, we obtain
$A_h(T)\ge2^{\lceil T\rceil-\lceil t\rceil}A_h(t)>w^{w-v}A_h(t)$.
The number of labelled copies of $F$ is at least $n^w/(w^{w-v}A_h(t))>\delta n^w$, proving Corollary~\ref{c:colour}.

For one colour and a single edge size $r$, $\mathcal M=E(F)$, $h=h(F)$ and the cost is the number of deleted edges divided by $n^r$.
Taking $K=4mw^{2w}\ge4$ and using $\log(K/\varepsilon)\le(\log_2 K)\log(2/\varepsilon)$ gives Theorem~\ref{t:main} with $C_F=512N^4\log_2 K$.
\end{proof}

\section{Concluding remarks}\label{sec:remarks}

Conlon and Fox~\cite[Section~6.5]{CF} asked for primitive
recursive, or even tower-type, bounds for general
hypergraph removal. Shapira~\cite[Problem~3.9]{Shapira}
asked whether simplex removal admits a bound of the
form $A_{r_0}(1/\varepsilon)$ with $r_0$ independent of $r$.
Theorem~\ref{t:main} gives bounds at a fixed Ackermann
level for families of bounded intersection height,
but does not settle the general question, since
$h(K_{r+1}^{(r)})=r$.

We conclude with an open problem on tetrahedron removal and two remarks connecting Theorem~\ref{t:product} to compact abelian groups and fractional decompositions.

\hd{A tower bound for the tetrahedron}
For $F=K_4^{(3)}$, Theorem~\ref{t:main} gives the wowzer bound $\delta^{-1}\le A_3(C_F\log(2/\varepsilon))$, arising from the interaction between level-$2$ energy steps and level-$3$ entropy steps.
Can one obtain a tower bound such as $\delta^{-1}\le A_2((2/\varepsilon)^C)$ for some constant~$C>0$?

\hd{Compact abelian groups}
Vena~\cite{Vena} asked whether arithmetic removal for homomorphisms of finite abelian groups extends to continuous homomorphisms of compact abelian groups.
Candela, Szegedy and Vena~\cite{CSV} proved a compact abelian group version for integer matrices whose maximal minors have greatest common divisor one, using invariant measurable hypergraphs.
The bound in Theorem~\ref{t:product} is independent of the sizes of the coordinate spaces, a useful feature for finite approximations in this setting.

\hd{Fractional decompositions}
Using Szemer\'edi's regularity lemma, Haxell and R\"odl~\cite{HR} showed that for every fixed graph $F$ with an edge, if an $n$-vertex graph $G$ has a fractional $F$-decomposition, then edge-disjoint copies of $F$ cover all but $o(n^2)$ edges of $G$.
Such a decomposition assigns weights $\omega_H\ge0$ to copies $H$ of $F$ in $G$ with $\sum_{H:\,a\in E(H)}\omega_H=1$ for every $a\in E(G)$.
Glock, K\"uhn and Osthus~\cite{GKO} asked for a proof of this result that avoids the regularity lemma.
When $|E(G)|=\Omega(n^2)$, choose one embedding for each copy and normalize the weights to obtain a probability law $P$ on $V(G)^{V(F)}$ supported on embeddings.
Since $\sum_H\omega_H=|E(G)|/|E(F)|$, for the uniform law $U$ on $V(G)^{V(F)}$ we have $P_e\le BU_e$ for every $e\in E(F)$, where $B=|E(F)|n^2/|E(G)|=O(1)$, matching the hypothesis of Theorem~\ref{t:product}.

\section*{Declaration on the use of AI}
The authors used generative AI tools to assist in discussing proof strategies, checking proofs, and improving exposition. 

\pdfbookmark[1]{References}{bibliography}

\end{document}